\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.08in,top=1in,bottom=1.04in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Multi-Receiver Suboptimality of Unrestricted Single-Letter Descriptions in the Heegard--Berger Problem: Linear-in-k, Binary-Side-Information, and Omega(k log k) Gaps},pdfauthor={Qian Peng and Peiwei Wu},pdfsubject={Information theory and source coding}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\textsc{doi}\,#1}}}

\title{\vspace{-2.2em}Multi-Receiver Suboptimality of Unrestricted\\
Single-Letter Descriptions in the Heegard--Berger Problem:\\[.35em]
\large Linear-in-$k$, Binary-Side-Information, and $\Omega(k\log k)$ Gaps}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{December 28, 2026}
\begin{document}
\maketitle

\begin{abstract}
In the Heegard--Berger problem, an encoder describes a memoryless source to $k$ receivers with different side information. We compare the operational rate with the infimum of the single-letter rates obtained from finite ordered lists of descriptions. Each description may serve any nonempty subset of receivers. The subsets may recur and the auxiliaries may be arbitrarily correlated. Each receiver decodes its descriptions successively. Under Hamming loss on functions of the source, the excess rate can grow linearly with the number of receivers. For every $k\ge2$, the gap can exceed $0.23\lfloor k/2\rfloor$ bits per sample at distortion $2^{-12}$, even with full joint support and at most 512 side information symbols per receiver. When $k\ge16$, binary observations and binary demands suffice for a linear gap at distortion $2^{-16}$. At any fixed common distortion below one, the worst gap has order $k\log k$ under a sufficiently large polynomial bound on individual side alphabet sizes. Our block code matches complementary records across time so that each receiver can recover its answers from its own observations. A direct-sum theorem shows that the rate penalties of independent receiver pairs add even when descriptions are shared across pairs.
\end{abstract}

\section{Introduction}\label{sec:1}

In the Heegard--Berger problem, one message must serve several receivers, each with its own side information and distortion constraint. For two receivers, Heegard and Berger~\cite{HB} proposed a common description followed by a private refinement for each receiver. In our companion paper~\cite{PW}, we gave an example in which a block code achieves a rate strictly below the infimum over such single-letter schemes. The encoder pairs positions so that each receiver can read the answer it needs at one position from its own observation at the other.

With more receivers the encoder may address a description to any subset of them. Can such sharing eliminate the rate penalty? Even with two independent copies of the example, one description can reach a member of each pair and reduce the cost of both refinements. We show that the penalties nevertheless add. The saving on later refinements is bounded by the cost of conveying information about one pair's source to the other pair. This observation lets us determine how the worst gap grows when the side information alphabets are bounded or grow polynomially with the number of receivers.

\subsection{Model and scope}
Let $k\ge1$ and $[k]=\{1,\ldots,k\}$. The source and side information sequences consist of independent copies of $(X,Y_1,\ldots,Y_k)$ on nonempty finite alphabets. At block length $b\ge1$ the encoder observes only $X^b$ and broadcasts a fixed-length message $M$. Receiver $i$ uses $(M,Y_i^b)$ to form $\widehat X_i^b$ in a finite reproduction alphabet. For bounded nonnegative losses $d_i$, a code of length $n$ bits has rate and distortions
\[
 R=n/b,\qquad e_i=b^{-1}\sum_{t=1}^b\mathbb E\,d_i(X_t,\widehat X_{i,t}).
\]
The operational rate $R_*(D)$ is the least rate at budgets $D=(D_1,\ldots,D_k)$ in the closed upward hull of these points, with value $+\infty$ on an empty fiber. Repetition and concatenation give the usual asymptotic interpretation. In particular, zero distortion means vanishing expected average loss. Since each receiver acts on its own observation, performance depends on the side information only through the marginal channels $P_{Y_i|X}$. Logarithms are to base two unless denoted by $\ln$. Alphabet sizes such as $|X|$ refer to the designated alphabets. For \emph{function Hamming loss}, $d_i(x,z)=\mathbf1\{z\ne A_i(x)\}$ for a prescribed function $A_i$. We compare rates only at feasible budgets.

We denote the common-plus-private rate by $C$ and the ordered-subset rate by $L$. Both are achievable, and $R_*\le L\le C$ (Section~\ref{sec:2}). The word \emph{unrestricted} refers to the length and order of the list, repetitions of target sets, and the joint law and finite alphabets of the auxiliaries. The comparison concerns the specific rate in~\eqref{eq:1} and its successive decoding rule. It leaves open the possibility of other single-letter characterizations.

\subsection{Relation to earlier bounds}
Heegard and Berger~\cite{HB} and Kaspi~\cite{Kaspi} studied the case in which one of two decoders has no side information. Our model also allows two informative observations with neither stochastically degraded with respect to the other. Under stochastic degradation the nested description formula is exact~\cite{HB,TCG}. For a lossless function demand, Timo, Oechtering and Wigger~\cite{TOW} obtained another equality case under a conditional less-noisy order and an entropy comparison. We give both arguments in Section~\ref{sec:9}.

For three receivers, Timo, Chan and Grant~\cite[Example~3]{TCG} showed that the expression in~\cite[Theorem~2]{HB} can give zero when communication is necessary. We show that this uncorrected expression $H_0$ vanishes throughout the feasible domain for $k\ge3$. A different issue arises in the revised subset construction of~\cite{TCG}. As Unal and Wagner~\cite{UWLP} explain, a typicality check against selected predecessors can leave the encoder without a jointly typical input at the next step. In Proposition~4 the encoder checks each word against the entire preceding list, while each receiver decodes its own layers successively. Our converse does not cover the simultaneous decoding constraints of~\cite{UWLP}.

In complementary delivery~\cite{TGK}, each receiver knows the component sought by the other. In our construction the encoder creates complementarity across \emph{positions} for each receiver separately. With deterministic observations and vanishing error on function demands, the problem is also related to computation broadcast~\cite{SJ}. Watanabe~\cite{Wat} showed that joint coding of independent components can improve on separate coding when the same two receivers observe both components with opposite degradation orders. In Theorem~\ref{thm:ds}, each group of receivers observes and makes demands on its own component, although a description may serve several groups.

\subsection{Main results}
In the statements below, $a=\lfloor k/2\rfloor$ counts the receiver pairs and $c=k-2a$ indicates whether one receiver remains. A single budget $D$ means $D_i=D$ for all $i$. The growth assertions in Theorem~\ref{thm:growth} concern $k\ge2$ at each fixed $0\le D<1$. The constant bound on the side alphabet sizes for a linear gap and the exponent in the polynomial bound may depend on $D$. Both remain fixed as $k$ varies.

\begin{theorem}[Finite gaps]\label{thm:finite}
For each $k\ge2$ there are function Hamming instances with $|X|=2^{31a+c}$ and $|Y_i|\le512$ such that at $D=2^{-12}$,
\[
 R_*\le a(15+2^{-10})+c,\qquad C-R_*\ge L-R_*>\tfrac{23}{100}a.
\]
One instance has deterministic observations and another has full joint support. In the deterministic instance the bounds hold on the entire cube $0\le D_i\le2^{-12}$, with $L-R_*\ge a\log(6/5)$ at its origin.
\end{theorem}

\begin{theorem}[Binary observations]\label{thm:binary}
For every $k\ge16$ there is an instance with binary observations and binary function demands, $|X|=2^{30\lfloor k/16\rfloor}$ and
\[
 L-R_*>\tfrac1{100}\lfloor k/16\rfloor\qquad\text{at } D=2^{-16}.
\]
Thus two is the minimum possible maximum side alphabet size for a strict gap in this range.
\end{theorem}

\begin{theorem}[Distortion and growth]\label{thm:growth}
At fixed nonnegative function Hamming budgets, the supremum of $L-R_*$ over finite instances is infinite if at least two budgets are below one. Otherwise $C=L=R_*$ for every instance. For each fixed common $0\le D<1$ there are instances with polynomial individual side alphabet sizes and
\[
 L-R_*\ge a(\log k+1).
\]
For any bounded losses, $C-R_*\le\sum_i\log |Y_i|$ at feasible budgets. Hence the worst gap has linear order for bounded individual side sizes and order $k\log k$ for a sufficiently large fixed polynomial envelope.
\end{theorem}

\subsection*{Proof overview}
Our code and converse depend on different properties of the same set of records. A record consists of two questions and two answers. Reversing the tag attached to a record interchanges their roles. The encoder describes a permutation that matches records of opposite orientations. For the converse, the common description induces a posterior distribution on records. For any two prediction rules we form a matrix indicating which question pairs admit the predicted answers. A bound on its spectral norm controls the entropy difference in the converse uniformly over all posteriors.

Sections~\ref{sec:2} and~\ref{sec:3} establish achievability and give a countable criterion for equality with the operational rate. Section~\ref{sec:4} develops the matching code and converse. Sections~\ref{sec:5} and~\ref{sec:6} establish the norm bound for a random relation and determine the smallest alphabets certified by our moment test. The direct-sum theorem in Section~\ref{sec:7} completes the proof of Theorem~\ref{thm:finite}.

Section~\ref{sec:8} extends the gap to a common loss function with several acceptable answers. Section~\ref{sec:9} examines equality cases. For Theorem~\ref{thm:growth} in Section~\ref{sec:10}, pricing each error at the logarithm of the answer alphabet size keeps the entropy penalty bounded as the alphabet grows. For Theorem~\ref{thm:binary} in Section~\ref{sec:11}, reversal symmetry removes the tag. Each receiver can then copy one bit at a matched position, and merging the bit receivers recovers the converse.

\section{Three single-letter rates}\label{sec:2}

The three expressions differ in how the descriptions are shared and how their rates are charged. With $Y=(Y_1,\ldots,Y_k)$, the tuple of finite descriptions satisfies $U-X-Y$ in each case. We take the lower boundary of the closed convex upward hull of the resulting costs and actual losses, with the same empty-fiber convention as for $R_*$. All three regions have the same feasible distortion vectors, since sending $X$ attains the minima $\mathbb E[\min_z d_i(X,z)]$ simultaneously.

\paragraph{Common and private descriptions.} For $C$, the tuple $U=(W,P_1,\ldots,P_k)$ consists of a common description and one private description per receiver. The corresponding decoder inputs are $(W,P_i,Y_i)$. The cost is
\[
 \max_i I(X;W\mid Y_i)+\sum_i I(X;P_i\mid W,Y_i).
\]
\paragraph{Ordered subset descriptions.} For $L$, the encoder may use any finite sequence $U_1,\ldots,U_s$ with nonempty target sets $S_j\subseteq[k]$, allowing repetitions. The tuple $V_{ij}=(U_h:h<j,\ i\in S_h)$ records the layers a receiver has decoded before a given step. Receiver $i$ reconstructs from $(V_{i,s+1},Y_i)$. The cost is
\begin{equation}\label{eq:1}
 \sum_{j=1}^s\max_{i\in S_j} H(U_j\mid V_{ij},Y_i)-H(U_1,\ldots,U_s\mid X).
\end{equation}
By the chain rule, the single entropy subtraction amounts to subtracting $H(U_j\mid X,U_{<j})$ from the corresponding maximum at each layer. For every $i\in S_j$,
\[
 H(U_j\mid V_{ij},Y_i)\ge H(U_j\mid X,U_{<j},Y_i)=H(U_j\mid X,U_{<j}),
\]
so each net term is nonnegative. For $C$, replacing the private joint law given $(X,W)$ by the product of its marginals preserves all private costs and losses. Sending $W$ first and the private descriptions next in~\eqref{eq:1} thus gives $L\le C$. Every lower bound for $L$ also holds if we restrict~\eqref{eq:1} to one layer per subset in decreasing order of cardinality, or increase the charges while retaining the same decoding rules.
\paragraph{The uncorrected subset sum.} The expression $H_0$ assigns one $U_S$ to each nonempty subset. Each receiver again reconstructs from its side information and the descriptions addressed to it. The cost is
\begin{equation}\label{eq:2}
 \sum_{S\ne\varnothing}\max_{i\in S} I(X;U_S\mid Y_i,(U_T:T\supsetneq S)).
\end{equation}
Here the only constraint on the joint law is the Markov condition. Additional independence or covering constraints change the optimization. At $k=2$, \eqref{eq:2} equals $C$. For $k\ge3$, \eqref{eq:2} can fall below the operational rate~\cite{TCG}. A useful comparison arises when the descriptions are generated by a conditional product law given $X$ and their strict supersets. In decreasing order of set size, the negative entropies in~\eqref{eq:1} then condition only on $X$ and strict supersets. Any additional layers already decoded can only reduce the positive entropies. Hence the lower bounds for $L$ apply to this variant as well.

\begin{proposition}
Every point generated by \eqref{eq:1} is achievable. Consequently $R_*\le L\le C$.
\end{proposition}
\begin{proof}
For a fixed list, kernel and reconstruction maps, we generate an independent i.i.d.\ marginal codebook for each layer $j$ at rate $I(X,U_{<j};U_j)+\epsilon$. The encoder selects the first index whose codeword is jointly typical with the source and \emph{all} previously selected words, declaring failure if there is none. We assign indices independently and uniformly to bins at the net rate in~\eqref{eq:1} plus $3\epsilon$. The encoder sends the bin label, or the index itself if this costs less. Each target seeks a unique index in the bin whose word is jointly typical with its side information and previously decoded words. The encoder's search is independent of the bin labels. The code specifies fixed outputs on failure.

Here typicality requires empirical frequencies close to the prescribed law and excludes events of probability zero. For a fixed typical word of a variable $B$, a fresh i.i.d.\ marginal word of $A$ is jointly typical with probability between $2^{-b(I(A;B)+\eta)}$ and $2^{-b(I(A;B)-\eta)}$ for large $b$. The tolerances are sufficiently small, with the output tolerance slightly larger than the input tolerance. For the lower bound, rounding the conditional counts in each positive row while preserving zeros gives a compatible joint type. By the multinomial bounds each conditional type contains between $(b+1)^{-|\mathcal A||\mathcal B|}2^{bH_{\rm type}(A|B)}$ and $2^{bH_{\rm type}(A|B)}$ words, since the empirical type is a mode under its own law. Multiplication by the marginal word probability and, for the upper bound, summation over polynomially many types give the stated exponents by entropy continuity. Nested tolerances with $\eta<\epsilon/2$ suffice for the finitely many steps. Independence of the trials makes the covering failure probability vanish. Given typical selected words and source, the side information is jointly typical with them with probability tending to one by conditional frequency concentration.

For a binned layer, let $R_j$ denote the bin rate. Even conditional on all codewords and selected indices, a distinct index collides with the selected one with probability $2^{-bR_j}$ up to rounding. After extracting this factor, we can enlarge the union bound to include all indices. Each original candidate word is independent of the true earlier words and the side information before conditioning on the encoder's search outcome. Thus the exponent in the union bound is at most
\[
 I(X,U_{<j};U_j)+\epsilon-R_j-I(U_j;V_{ij},Y_i)+\eta
 \le -2\epsilon+\eta<0.
\]
The bound applies at the first decoding error, when all previous words are correct. With finitely many layers and targets the total failure probability tends to zero. Some deterministic code does at least as well as the ensemble average. On success the empirical losses are simultaneously close to their prescribed values, and on failure they remain bounded. Letting the tolerances and $\epsilon$ tend to zero gives achievability of each generator. Time sharing and closure give the result for the whole region.
\end{proof}

\section{Exact rate and an instance criterion}\label{sec:3}

Proposition~4 raises the question of when a longer block can improve on the single-letter rates. Matsuta and Uyematsu~\cite{MU} studied general-source formulas for many decoders. In our memoryless setting the decoder maps themselves form a convenient block auxiliary. For block length $b$, let $\mathcal F_b$ be the set of tuples of maps $f_i:\mathcal Y_i^b\to\widehat{\mathcal X}_i^b$. A stochastic matrix $P_{F|X^b}$ with this output set determines the reconstructions $F_i(Y_i^b)$ and their expected per-letter losses $e_i$. The corresponding rate is
\[
 \mathcal R_b(P)=b^{-1}\max_i I(X^b;F\mid Y_i^b).
\]
\paragraph{Regularization.} The operational region is the closed upward hull of the union of the points $(\mathcal R_b(P),e)$ over $b,P$. A single common layer on supersymbols achieves each point by Section~\ref{sec:2}. Conversely, the message of any fixed block code specifies a tuple of decoder maps. Merging messages with identical tuples can only reduce the conditional mutual information, which is bounded by the broadcast length. Concatenation gives convexity in the closure. This representation specifies the auxiliary alphabet for every block length.

\paragraph{Testing equality.} We can compare the regions by assigning a price to each distortion coordinate. For $A=C$ or $L$ and a nonnegative rational price vector $\mu$, let
\[
 h_A(\mu)=\inf_{\text{one-letter generators}}\{\text{cost}+\mu\cdot e\},\quad
 b_j(\mu)=\min_{P_{F|X^j}}\{ \mathcal R_j(P)+\mu\cdot e\}.
\]
Then
\begin{equation}\label{eq:3}
 \boxed{\quad A=R_* \text{ as regions}\quad\Longleftrightarrow\quad
 b_j(\mu)\ge h_A(\mu)\quad\text{for every }j\ge1,\ \mu\in\mathbb Q_+^k.\quad}
\end{equation}
A strict reverse inequality for one test is equivalent to $A(D)>R_*(D)$ at some feasible budget. More precisely, at any feasible budget vector $D$, the single-letter and operational rates are, respectively,
\begin{equation}\label{eq:4}
 \sup_{\mu\in\mathbb Q_+^k}[h_A(\mu)-\mu\cdot D],
 \qquad
 \sup_{\mu\in\mathbb Q_+^k}[\inf_{j\ge1} b_j(\mu)-\mu\cdot D].
\end{equation}
Both assertions follow by separation of closed convex upward sets. The normals may be taken nonnegative. At feasible distortions a strictly separating normal must have a positive rate coefficient, since both sets allow transmission of $X$ and attainment of all componentwise minimum losses. We normalize this coefficient to one. Bounded losses make the support infima Lipschitz continuous in the prices, so rational prices suffice. Outside the feasible domain both rates are infinite. The block infimum also equals the limit by subadditivity of $j b_j(\mu)$, which follows from independent kernels and $\max_i(u_i+v_i)\le\max_i u_i+\max_i v_i$.

For $C$, each fixed $j,\mu$ leads to compact finite-dimensional optimizations. Given $W=w$, the decoder map from $Y_i$ to the reproduction can serve as the private symbol. This substitution preserves losses and can only reduce cost by data processing, so $|P_i|\le|\widehat{\mathcal X}_i|^{|\mathcal Y_i|}$. Reducing the support of $W$ requires preserving $|X|-1$ prior coordinates and the averages over $w$ of the $k$ entropies $H(X|Y_i,W=w)$, $k$ private costs and $k$ losses. Carath\'eodory's theorem gives at most $|X|+3k$ values of $w$. Including an independent time-sharing index in $W$ costs at most the average of the common maxima.

For $L$, the infimum ranges over all finite target lists and alphabet sizes. Equivalently, for every rational block kernel and price and every integer $r>0$, there must be a finite rational one-letter kernel and decoding rules with priced cost below the block value plus $1/r$. Density and continuity in each fixed dimension give this formulation of~\eqref{eq:3}. For computable input laws and losses, bounds on $-x\log x$ over each coordinate interval of a rational mesh approximate any fixed finite minimum. Successively finer tests over increasing sets of block lengths and prices therefore detect strict failure for $C$. This argument gives no stopping rule for equality or for detecting strict failure for general $L$.

\paragraph{An ordered lower bound.} A complementary bound follows by revealing earlier demands to later receivers. At zero distortion, maximizing the following sum over permutations in the index coding model gives the bound of Unal and Wagner~\cite{UW}. We allow a separate error price for each demand. For any ordering of distinct receivers $i_1,\ldots,i_s$, let $A_{i_{<j}}=(A_{i_1},\ldots,A_{i_{j-1}})$, with analogous notation for side information. For function Hamming losses with demand alphabets $\mathcal A_i$ and prices $K_j\ge0$,
\begin{equation}\label{eq:5}
 R_*\ \ge\ \sum_{j=1}^s
 [H(A_{i_j}\mid A_{i_{<j}},Y_{i_{\le j}})-K_jD_{i_j}
 -\log(1+(|\mathcal A_{i_j}|-1)2^{-K_j})].
\end{equation}
To see this, we expand $H(M)$ successively with $B_j=(A_{i_{<j}}^b,Y_{i_{\le j}}^b)$. At step $j$, conditioning the residual entropy on $Y_{i_j}^b$ can only reduce it, and the chain rule gives
\[
 H(M\mid B_j)=H(A_{i_j}^b\mid B_j)-H(A_{i_j}^b\mid M,B_j)
                 +H(M\mid B_j,A_{i_j}^b).
\]
Independence across time makes the first term $b$ times the one-letter demand entropy in~\eqref{eq:5}. The receiver's estimates and the error bound in Section~\ref{sec:4} control the subtracted term coordinatewise. The final residual is nonnegative, and the inequality passes to the closure. At zero distortion all prices may tend to infinity. For example, two receivers demanding separate independent fair bits with constant side information give two bits in~\eqref{eq:5}, whereas the largest individual bound is one bit.

\section{A pair of receivers from a relation}\label{sec:4}

We now construct a pair for which the block and single-letter rates differ. The matching argument of~\cite{PW} starts with two positions. At the first, the receivers observe questions $(u,v)$ and seek answers $(a,b')$. At the second, the questions are $(a,b')$ and the answers are $(u,v)$. Each receiver can recover both answers by reading its own observations in reverse order. The encoder need only identify the matching. Our aim is to make such matches possible across time while limiting the success of every pair of one-letter prediction rules.

Let $E\subseteq[N]^4$ be a relation of size $m$. The source consists of a uniform record $Z=(u,v,a,b')\in E$ and an independent fair tag $T$. The source and observations are $X=(T,Z)$ and $Y_i=(T,Q_i)$, respectively, with Hamming loss on $A_i$. The two orientations are
\[
 (Q_1,Q_2,A_1,A_2)=
 \begin{cases}(u,v,a,b')&T=0,\\(a,b',u,v)&T=1.\end{cases}
\]
The answer alphabet may be $[N]$, or each answer may include the opposite tag. In the latter case the decoder knows the required tag, and an incorrect tag counts as an error. In either case the answer alphabet size $d$ is at most $2N$. For a fixed tag the questions and answers identify the record. With $E_0=E$ and $E_1$ the reversed relation, we define the largest spectral norm of a prediction matrix by
\[
 \rho=\max_{t,f,g}\left\|(\mathbf1\{(u,v,f(u),g(v))\in E_t\})_{u,v}\right\|_{2\to2},
\]
where $f,g:[N]\to[N]$. Invalid tagged answers give zero rows or columns. At zero loss we will compare a block rate of $\tfrac12\log m$ with a single-letter lower bound of $\log m-\log N-\log\rho$. A positive gap follows whenever
\begin{equation}\label{eq:6}
 \rho < (1-r)\sqrt m/N,\qquad 0<r<1.
\end{equation}

\subsection{Operational code}
We first bound the number of permutations needed to match words of equal type. Let $h=\lceil\log m\rceil$. For each length $\ell$ a list of $m^\ell(2\ell h+1)$ coordinate permutations suffices to map any word over $E$ to any word of the same type. Indeed, a uniform permutation sends a word uniformly over its type class, so it matches any prescribed pair of equal type with probability at least $m^{-\ell}$. For independent draws the union bound on failure is $m^{2\ell}\exp(-2\ell h-1)<1$. Repetitions are allowed, and the first successful list in a fixed order suffices.

In a block of length $b$ the encoder retains the first $\ell$ positions of each tag, where $\ell$ is the smaller tag count. Conditional on the tags, the two record words are independent and uniform. The encoder gives the second word the type of the first by replacing $q=\tfrac12\sum_z |N_z-N'_z|$ excess entries, where the counts refer to the two words. It sends only the index of a matching permutation, padded for the largest possible list. Both receivers know the position lists from the tags. Each copies its own question from the matched position in both directions. Errors are confined to the $2q$ positions in edited pairs and the unmatched positions. Conditional on the tags, each count difference has variance $2\ell(1-1/m)/m$. Cauchy--Schwarz gives $\mathbb E[2q\mid T^b]\le\sqrt{2\ell(m-1)}$, and the mean absolute tag imbalance is at most $\sqrt b$. Hence
\begin{equation}\label{eq:7}
 R_{\rm code}\le\tfrac12\log m+\frac{\log(bh+1)+1}{b},\qquad
 e_i\le\sqrt{(m-1)/b}+1/\sqrt b.
\end{equation}
Unpaired positions receive a default answer, and for $\ell=0$ the empty permutation is unique. In particular, $R_*(0,0)\le\tfrac12\log m$. Since the lists are fixed before encoding, the code requires no common randomness.

\subsection{Posterior inequality}
The converse must hold for every posterior induced by the common description. For a fixed common-plus-private kernel, we condition on any positive-probability value $(w,t)$ of $(W,T)$. All entropies and marginals in~\eqref{eq:8} refer to the resulting posterior $p$ of $Z$. For a record $z$ with questions $q_i$ and answers $a_i$, let
\[
 b_z=\sqrt{p_{Q_1}(q_1)p_{Q_2}(q_2)}
       p_{A_1|Q_1}(a_1|q_1)p_{A_2|Q_2}(a_2|q_2).
\]
Conditional laws on null events may be specified arbitrarily. Jensen's inequality gives the first bound in
\begin{equation}\label{eq:8}
 H(Z)-\tfrac12\sum_i H(Q_i)-\sum_i H(A_i|Q_i)
 =\sum_{p_z>0}p_z\log(b_z/p_z)\le\log\sum_{z\in E} b_z\le\log\rho.
\end{equation}
For the last bound, we draw predictions independently at each question from the conditional answer laws. At $(q_1,q_2)$ the expected matrix entry is the sum, over compatible records, of the products of the two prediction probabilities. Indeed, at a fixed tag, each answer pair specifies at most one record with these questions. Thus $\sum_z b_z$ is the expected bilinear form of the prediction matrix on the two square-root marginal vectors. Both vectors have norm one. Only the random predictions in this argument need to be independent.

To allow errors, we assign a price $K\ge0$ to each wrong answer and write $c_K(d)=\log(1+(d-1)2^{-K})\le2(d-1)2^{-K}$. Comparing the conditional answer law with the distribution proportional to $2^{-K\mathbf1\{a\ne\hat a\}}$ gives $H(A_i|W,P_i,Y_i)\le K e_i+c_K(d)$. Since $A_i$ is a function of $X$, each private cost is at least $H(A_i|W,Y_i)-K e_i-c_K(d)$.

We lower bound the common cost by the arithmetic mean of the two mutual informations \emph{before} conditioning on a tag or description value. The prior term satisfies $H(X|Y_i)=\log m-H(Q_i|T)\ge\log m-\log N$, and the posterior term is $H(X|W,Y_i)=H(Z|W,T)-H(Q_i|W,T)$. Adding the two private costs leaves precisely the negative of the left side of~\eqref{eq:8}, averaged over $(W,T)$, as the posterior contribution. Thus every rate $R$ and budget pair $(D_1,D_2)$ in the common-plus-private region satisfy
\begin{equation}\label{eq:9}
 R+K(D_1+D_2)\ \ge\ \log m-\log N-\log\rho-2c_K(d)
 \ >\ \tfrac12\log m-\log(1-r)-2c_K(d).
\end{equation}
The first inequality defines a closed half-space without any norm threshold. The strict comparison follows from the fixed margin in~\eqref{eq:6}. At zero distortion, $K$ may tend to infinity after closure. Theorem~\ref{thm:ds} will extend this lower bound to every ordered list for the pair.

\section{Existence of the relation}\label{sec:5}

The matching code works for every relation of a given size. The difficulty is to satisfy~\eqref{eq:6} simultaneously for all $N^{2N}$ pairs of prediction tables in both orientations. We do so by averaging high moments over two unit spheres before applying a union bound. For positive integers $N,m$ with $p=m/N^4\in(0,1/2]$ and $0<r<1-\sqrt p$, we define the following quantities, using the continuous extension at $p=1/2$.
\[
 C_p=\frac{\ln((1-p)/p)}{1-2p},\quad C_{1/2}=2,\qquad
 t=N^2 C_p((1-r)\sqrt p-p)^2,\qquad
 d_{N,\ell}=\prod_{j=1}^\ell\frac{2j-1}{N+2j-2}.
\]
Our sufficient condition is that some integer $\ell\ge1$ satisfy
\begin{equation}\label{eq:10}
 \boxed{\quad B_\ell(t):=\frac{8N^{2N} \ell!}{t^\ell d_{N,\ell}^2}<1.\quad}
\end{equation}
We show that~\eqref{eq:10} guarantees a relation of size $m$ satisfying~\eqref{eq:6}.

In the random relation each of the $N^4$ records is included independently with probability $p$. For a fixed orientation and a fixed pair of tables, distinct cells test distinct records even when the predicted values repeat. The centered prediction matrix $Z_0$ therefore has independent centered Bernoulli entries.

For a Bernoulli variable $B$ of mean $p$ we use the Kearns--Saul inequality~\cite{KS},
$\ln\mathbb E e^{s(B-p)}\le s^2/(4 C_p)$.
To see this, let $h=\tfrac12\ln((1-p)/p)$. The left side equals
$(1/2-p)s+\ln\cosh(h-s/2)-\ln\cosh h$.
The function $v\mapsto\ln\cosh\sqrt v$ is concave on $v\ge0$ because $\tanh u/u$ decreases for $u>0$, as follows by differentiation from $\sinh(2u)\ge2u$. The tangent at $h^2$ has slope $\tanh(h)/(2h)=1/C_p$, interpreted by continuity at zero. Evaluating it at $(h-s/2)^2$ cancels the linear term and gives the inequality. For fixed real unit vectors $x,y$, the squared coefficients of $x^\top Z_0 y$ sum to one. Independence and the optimized exponential Markov bound give a two-sided tail of at most $2e^{-C_p z^2}$ at $z>0$. Integration bounds the moment of order $2\ell$ by $2(\ell!) C_p^{-\ell}$.

We pass from bilinear forms to the spectral norm by averaging over independent uniform directions $x,y$ on the unit sphere. For any fixed real matrix $M$,
\[
 \mathbb E_{x,y}|x^\top My|^{2\ell}
 =d_{N,\ell}\mathbb E_y\|My\|^{2\ell}\ge d_{N,\ell}^2\|M\|^{2\ell}.
\]
The equality follows from rotational invariance. The inequality follows by projecting the second vector onto a top right singular direction, which gives another factor of $d_{N,\ell}$. To compute this coordinate moment, we decompose a standard Gaussian vector into its radius and an independent uniform direction. Integration by parts gives successive even-moment ratios $2j-1$ for a coordinate and $N+2j-2$ for the radius. The probability that any centered norm reaches $N((1-r)\sqrt p-p)$ is thus at most $B_\ell(t)/2$ by Markov's inequality and a union bound over the $2N^{2N}$ choices. The mean matrix has norm $Np$.

It remains to ensure that the relation contains at least $m$ records. This event has probability at least $1/2$. Indeed, let $u=N^4-m\ge m$ and let $b_j$ denote the binomial mass. The ratios $b_{m-j}/b_{m+j-1}$ for $1\le j\le m$ start at $u/(u+1)$, and the multiplier from $j$ to $j+1$ is
\[
 \frac{1-(j/m)^2}{(1+1/u)^2-(j/u)^2}\le1.
\]
Pairing the masses below the mean with those at or above it gives the desired probability. By~\eqref{eq:10}, a norm violation is strictly less likely, so both requirements can hold simultaneously. Deleting excess records preserves~\eqref{eq:6}, since testing absolute vectors shows that entrywise decrease of a nonnegative matrix cannot increase its spectral norm. The lexicographically first size-$m$ subset satisfying~\eqref{eq:6} specifies a witness. For rational $r$, this condition is decidable by testing positive definiteness of $(1-r)^2(m/N^2)I-M^\top M$ for every prediction matrix.

\section{Constants and the limits of the size calculation}\label{sec:6}

The first row below gives the parameters for Theorem~\ref{thm:finite}. Each row satisfies~\eqref{eq:10}. Consequently~\eqref{eq:7} gives a rate at most $\tfrac12\log m+\epsilon$ and~\eqref{eq:9} gives a pair gap strictly above the last entry in the row. Section~\ref{sec:7} shows that the bound per pair also holds for odd receiver counts.

\begin{center}
\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$N$ & $m$ & $\ell$ & $r$ & $b$ & $K$ & $D$ & $\epsilon$ & Gap per pair\\
\midrule
256 & $2^{30}$ & 3744 & $1/6$ & $2^{64}$ & 32 & $2^{-12}$ & $2^{-10}$ & $23/100$\\
96 & $2^{24}$ & 1200 & $1/512$ & $2^{66}$ & 32 & $2^{-18}$ & $2^{-14}$ & $2^{-10}$\\
95 & $13\,919\,681$ & 1177 & $2^{-34}$ & $2^{128}$ & 64 & $2^{-44}$ & $2^{-40}$ & $2^{-35}$\\
100 & $12\,323\,130$ & 1250 & $2^{-34}$ & $2^{128}$ & 64 & $2^{-44}$ & $2^{-40}$ & $2^{-35}$\\
\bottomrule
\end{tabular}
\end{center}

In the first row, $(6/5)^{23}>2^6$ gives the lower bound $g=6/23$ on $-\log(1-r)$. In the remaining rows $g=r$ suffices. Subtracting $2KD+4(2N-1)2^{-K}+\epsilon$ from this lower bound leaves more than the last entry in each row. Both terms in the error bound in~\eqref{eq:7} are less than $D/4$.

\paragraph{Full support at positive distortion.}
The slack in the error bound allows a small amount of noise. Independently for each receiver and sample, the channel replaces the side symbol by a uniform symbol with probability $2^{-192}$. Every side tuple then has positive conditional probability at each source letter. For a given receiver we count the entire block as erroneous if any of \emph{its} symbols is replaced, with default outputs on invalid indices. The additional expected loss is at most $b2^{-192}<D/2$, regardless of the number of other receivers.

For the converse, any kernel for the noisy observations also defines a description for the clean observations. Degradation can only increase the positive conditional entropies in~\eqref{eq:1}, and the negative term is unchanged. A decoder with clean observations can simulate the channel and can do at least as well by minimizing its conditional expected loss deterministically. Thus the clean rate is a lower bound on the noisy rate, also after convexification and closure. Writing the mutual informations as differences of description entropies gives the same comparison for $C$. We need this argument only at the stated positive budget.

\subsection{Minimum alphabet budgets for the moment test}
How small can the alphabets be if we rely on~\eqref{eq:10}? The optimization here ranges over the integers $N,m,\ell$ in Section~\ref{sec:5} and all admissible positive slacks $r$. The side budget is $2N$ and the source size is $2m$. At $r=0$ the exponent becomes $N^2G(\sqrt m/N^2)$, where
\[
 G(x)=x^2(1-x)^2\,\frac{\ln((1-x^2)/x^2)}{1-2x^2}.
\]
The value at $x=1/\sqrt{2}$ is defined by continuity. Since increasing $r$ decreases $t$ throughout the admissible interval, failure at zero slack rules out every positive slack. The accompanying program verifies the finite comparisons in the argument below.

\begin{enumerate}
\item $G$ increases up to $0.414$ and is below $71/500$ on $(0,1/\sqrt2]$. On the increasing interval the derivative sign is the sign of
$(1-2x+2x^3)\ln((1-x^2)/x^2)-(1-2x^2)/(1+x)$.
On $(0,.4]$ the check uses intervals of width $1/40$, with the first polynomial evaluated at the right endpoint, the logarithm bounded below by $33/20$, and the subtracted rational function evaluated at the left endpoint. On $[.4,.414]$ the corresponding width and lower bound are $.001$ and $157/100$. For the upper bound on $[.4,.5]$, intervals of width $1/2000$ suffice, with $x^2(1-x)^2$ evaluated at the right endpoint and $C_{x^2}$ at the left. The latter factor decreases because $\operatorname{atanh}(z)/z$ increases on $[0,1)$ by its power series, with $z=1-2x^2$. Beyond $.5$ both factors decrease.
\item For every $N<95$, even the upper bound $t=(71/500)N^2$ fails the test. At $N=95$ the zero-slack exponent for $m=13\,919\,680$ fails and the argument of the function is below $.414$. Monotonicity therefore excludes every smaller $m$ at that $N$. For $95\le N<200$ the zero-slack test fails at $m_0=12\,323\,129$ in every case, with all arguments below $.4$.
\item For $N\ge200$ and $m\le m_0$, monotonicity and dropping $(1-x)^2$ give
\[
 t\le \frac{m_0}{N^2}\frac{\ln(N^4/m_0)}{1-2m_0/N^4}<2N\ln N.
\]
The middle bound decreases since $\ln(200^4/m_0)>2$ and the inequality holds at 200. As $\ell!/t^\ell\ge e^{-t}$ and $d_{N,\ell}\le1$, \eqref{eq:10} fails.
\item Each exclusion requires only finitely many moment orders. Starting from $B_0=8N^{2N}$, the successive ratio is
$j(N+2j-2)^2/((2j-1)^2t)$, which is at least $j/t$. Thus it suffices to test the end of each decreasing run through $\lfloor t\rfloor+1$. Upper bounds on the exponent certify failure and lower bounds certify success. For logarithms, the program first rescales the argument by powers of two to obtain $q\in[1,2]$. With $z=(q-1)/(q+1)$, it evaluates $2\sum_{i=0}^{20}z^{2i+1}/(2i+1)$ and bounds the tail by $2z^{43}/(43(1-z^2))$. The computation uses outward rounding on a $2^{-60}$ grid, scaled integer square roots and cross multiplication in~\eqref{eq:10}.

\end{enumerate}
Thus the third row minimizes the side budget and, at that budget, the source size. The fourth row minimizes the source size over the entire range of the moment test. The respective pairs $(2m,2N)$ are $(27\,839\,362,190)$ and $(24\,646\,260,200)$. These minima concern the sufficient condition in~\eqref{eq:10} alone. Other constructions could require smaller alphabets.

\section{Independent groups and scaling}\label{sec:7}

Why should the gaps add when descriptions can be shared? Suppose a layer reaches receivers 1 and 3 in the pairs $\{1,2\}$ and $\{3,4\}$. Charging both pairs its full entropy counts one transmission twice. Charging only the first pair leaves receiver 3 with information that may reduce the cost of later layers. We bound this saving by the extra cost of conveying information about the second source to the first pair. The argument applies to any number of groups.

\begin{theorem}[Direct sum]\label{thm:ds}
Partition receivers into groups of size one or two. Let the source be a tuple of independent $X_j$, one per group. In group $j$ all losses and individual side channels depend on $X_j$ alone. Write $C_j$ for the common-plus-private rate of a pair and for the ordinary single-receiver rate of a singleton, in both cases evaluated at the local budgets. Then
\begin{equation}\label{eq:11}
 R_*=\sum_j R_{*,j},\qquad L=\sum_j C_j.
\end{equation}
The first identity works for groups of any size. In particular $L=C$ for two receivers, for every law and every feasible budget.
\end{theorem}
\begin{proof}

\emph{Operational identity.} Since each receiver's channel and expected loss are unchanged, we may couple the side observations independently conditional on the source. For a block message $M$, averaging the encoder over the other components gives a kernel conditional on $X_j^b$. Locality gives $M-X_j^b-(Y_i^b:i\text{ in group }j)$. For every such $i$,
\[
 I(X_j^b;M\mid Y_i^b)=I(X_j^b;M)-I(M;Y_i^b)\le I(X_j^b;M).
\]
Thus the group can use $M$ as the common auxiliary of Section~\ref{sec:3}, merging identical decoding maps if necessary. Its rate is at most $I(X_j^b;M)/b$ with the original local losses. Independence gives $\sum_j I(X_j^b;M)\le I(X^b;M)\le H(M)$. The reverse inequality follows by repeating the local codes to a common block length and concatenating their messages.

\emph{Layer identity.} Concatenating the local common and private descriptions with independent kernels across groups gives the upper bound. For the converse we order the groups arbitrarily and assign each layer to the first group it reaches. At group $j$, let $B$ collect all layers assigned to earlier groups and let $U$ consist of the layers assigned to the current group, in their original order.

Restricting each maximum in~\eqref{eq:1} for this group to targets in group $j$ and conditioning additionally on $B$ can only reduce the charge. This holds even for layers in $B$ transmitted later in the list. Every predecessor received by a retained target belongs to $B$ or to the current group of layers. The chain rule in group order writes the negative joint entropy as $-\sum_j H(U|X,B)$. The actual transmission order is unchanged.

Within a pair, let $F$ collect the layers addressed to both members and $P_i$ the layers addressed only to member $i$ within the pair. We bound each common-layer maximum below by a weighted average with the same weights $\lambda_1+\lambda_2=1$, $\lambda_i\ge0$ throughout. For member $i$ the resulting positive contribution is at least
\[
 \lambda_i H(F,P_i|B,Y_i)+(1-\lambda_i)H(P_i|F,B,Y_i).
\]
Applying the chain rule with weight $\lambda_i$ to all received layers gives the first term. The remaining weight on the private chain gives the second term after conditioning on all of $F$. Thus the charge for the group is at least
\begin{equation}\label{eq:12}
 \sum_i\lambda_i H(F|B,Y_i)+\sum_i H(P_i|F,B,Y_i)-H(U|X,B).
\end{equation}
The last term equals $-H(U|X_j,B)+I(X_{\ne j};U|X_j,B)$. The first of these two terms is bounded below by $-H(F|X_j,B)-\sum_i H(P_i|F,X_j,B)$. The Markov property of the side observations therefore bounds~\eqref{eq:12} below by
\[
 \sum_i\lambda_i I(X_j;F|B,Y_i)+\sum_i I(X_j;P_i|F,B,Y_i)
 +I(X_{\ne j};U|X_j,B).
\]
The natural local common auxiliary is $(B,F)$. We put unit weight on a receiver maximizing $I(X_j;B,F\mid Y_i)$ under this law. The additional common cost is $I(X_j;B\mid Y_i)\le I(X_j;B)$ by $B-X_j-Y_i$. Marginalizing $(B,U)$ given $X_j$ preserves each required joint law by locality, and the decoder can ignore the extra layers. For a singleton, all of $U$ serves as $F$, with weight one and no private term. Thus if $r_j$ denotes the resulting local cost, the charge for the group is at least
\[
 r_j-I(X_j;B)+I(X_{\ne j};U|X_j,B).
\]
It remains to show that the information already available to each group cannot reduce the total cost. With $X_{<j}$ and $X_{>j}$ denoting the preceding and following source components, let $\Phi_j=I(X_{\ge j};B|X_{<j})$. The next group starts with $(B,U)$, so
\[
 \Phi_{j+1}-\Phi_j=I(X_{>j};U|B,X_{\le j})-I(X_j;B|X_{<j})
 \le I(X_{\ne j};U|X_j,B)-I(X_j;B),
\]
by the chain rule and independence. In fact, the right side minus the potential difference is exactly
\[
 I(X_{<j};U\mid X_j,B)+I(X_j;X_{<j}\mid B)\ge0.
\]
Both endpoint potentials vanish. Summing gives the lower bound for each generator. A convex combination induces the same mixture of local points in each group. Along a convergent sequence with finite total rate, each nonnegative local rate is bounded by the total, and all losses are bounded. A common subsequence therefore gives points in all the closed local regions. This also passes the operational identity to the boundary. The componentwise minimum losses show that a full budget is infeasible precisely when some local budget is infeasible. A single group of two gives $L=C$ for that pair. The argument allowed arbitrary dependence among the original layers.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:finite}}
Theorem~\ref{thm:ds} applies to $a$ independent copies of any row of Section~\ref{sec:6}. When $c=1$, the remaining receiver has constant side information and demands an independent fair bit under Hamming loss. Sending it uncoded costs one bit, while the entropy error bound gives a local rate of at least $1-KD-2^{1-K}$. Hence
\begin{equation}\label{eq:13}
 \begin{aligned}
 R_* &\le a(\tfrac12\log m+\epsilon)+c,\\
 L &\ge a(\tfrac12\log m+g-2KD-4(2N-1)2^{-K})
              +c(1-KD-2^{1-K}).
 \end{aligned}
\end{equation}
Since $c\le a$, subtracting the first bound from the second gives
\[
 \frac{L-R_*}{a}\ge
 g-\epsilon-3KD-\bigl(4(2N-1)+2\bigr)2^{-K}.
\]
This lower bound exceeds the last entry in every row of the table in Section~\ref{sec:6}. At zero loss, the limit $K\to\infty$ in~\eqref{eq:9} and the asymptotic form of~\eqref{eq:7} give the sharper bound at the origin. When the number of receivers is odd, the extra bit contributes equally to both rates. Throughout the deterministic cube the zero-loss code gives the same upper bound, while the largest allowed budgets give the weakest lower bound. In the first row $2m=2^{31}$ and $2N=512$, giving $(2m)^a2^c=2^{31a+c}$ source letters and the side bound of Theorem~\ref{thm:finite}. In the noisy construction the individual replacement channels remain local, and their product has full support, including the singleton side alphabet of the additional receiver.

\paragraph{Adding receivers without enlarging the source.}
Duplicating a receiver or adding a constant demand preserves the operational upper bound at the corresponding budgets. For the list lower bound, we order the original pair first and all other targets last. The first group accounts for the full original source, so its charge is at least the pair cost. The remaining charge is nonnegative. Indeed, conditioning each remaining positive term on the first group's layers, the source and all preceding layers of the remaining group removes the side information by the joint Markov condition. The sum then cancels the remaining negative entropy. Thus a fixed strict gap persists for arbitrarily large $k$ with fixed alphabets. Independent copies allow the gap itself to grow with $k$.

\subsection{Unbounded and superlinear families}
A larger gap per pair is possible if the alphabets grow. For an integer $t\ge1$, let $N=64t\,16^t$, $p=4^{-t}$ and $m=pN^4$. A bound of $\rho<2Np$ in both orientations will save nearly $t$ bits per pair. For the independent selections of Section~\ref{sec:5}, a Euclidean $1/4$-net of size at most $9^N$ on each unit sphere suffices. Indeed, for a maximal $1/4$-separated set the disjoint open balls of radius $1/8$ lie in the ball of radius $9/8$. Approximating both vectors in a norm-attaining bilinear form costs at most half the norm. Since $C_p\ge2$, the probability that some centered norm is $\ge Np$ is at most
\[
 4(9N)^{2N}\exp(-N^2p^2/2)<1/2.
\]
Indeed, $Np^2/2=32t$ and $\ln(9N)<3+6+5t$, so $N(32t-2\ln(9N))>\ln 8$. The deletion argument in Section~\ref{sec:5} then gives a relation of the required size. At zero distortion, the first inequality of~\eqref{eq:9} and the code in~\eqref{eq:7} give a pair gap strictly larger than
\[
 \log\frac{\sqrt m}{N(2Np)}=\log\frac{\sqrt p}{2p}=t-1.
\]
For $t=\lceil\log k\rceil+2$, the product of $a$ independent pairs, with a constant demand if $k$ is odd, gives a gap of order $k\log k$ with $\log|X|=O(k\log k)$. In this family and in Theorem~\ref{thm:finite} the gap has the same order as the source bound $C\le H(X)\le\log|X|$.

The same family gives a multiplicative separation when $k\ge2$ is fixed and $t\to\infty$. For each pair the comparison rate is $\tfrac12\log m=2\log N-t=7t+2\log(64t)$, and the single-letter rate exceeds it by more than $t-1$. The operational rate is positive, since at zero rate each receiver could attain its budget from its side information alone by Section~\ref{sec:9}, forcing $L=0$. Thus $\liminf_{t\to\infty} L/R_*\ge8/7$ by~\eqref{eq:11}. For any instance with $R_*>0$, private one-receiver descriptions and the individual converses give $L\le C\le\sum_i W_i(D_i)\le kR_*$, with $W_i$ defined in Section~\ref{sec:9}.

\section{A common distortion function}\label{sec:8}

The gap can persist even when the receivers share a reproduction alphabet and a loss function that admits several correct answers per source letter. Attaching a long independent label to each answer makes it costly for a receiver to report another receiver's answer successfully. For the first row of Section~\ref{sec:6}, let $X^0$ denote the original tuple source and $A_i$ the demands. The augmented source includes independent uniform labels $J_i$ of $s=(16k+1)2^{16}$ bits, independent of $X^0$ and the side observations. Receiver $i$ also knows $J_i$. The reproduction alphabet consists of triples $(j,z,u)$, with $j\in[k]$, $z$ an $s$-bit label and $u$ an answer for receiver $j$. The common loss is zero exactly when $z=J_j$ and $u=A_j$, and one otherwise. Reporting its own index, known label and estimate leaves each receiver's error and the code rate unchanged.

To bound the probability that a receiver supplies another receiver's label, consider a generator of~\eqref{eq:1} with rate $R$ and let $V_i$ be the tuple received by $i$. A lower bound follows by retaining $i$ in the relevant maxima, discarding other nonnegative net terms and conditioning each subtracted entropy only on the source and earlier layers received by $i$. The chain rule gives
\[
 R\ge I(X^0,J_1,\ldots,J_k;V_i\mid Y_i,J_i)
 \ge (k-1)s-H(J_{-i}\mid V_i,Y_i,J_i),
\]
where $Y_i$ denotes the original side information and $J_{-i}$ collects the other labels. Let $p_i$ be the probability of reporting a different index and its correct label, regardless of the answer. The indicator of this event costs at most one bit. On the event the decoder's output specifies one of the other labels, leaving at most $(k-2)s$ bits of uncertainty. Otherwise at most $(k-1)s$ bits remain. Consequently $p_i s-1\le R$.

We can now recover a description for the original source. The first layer generates all labels for everyone at zero cost, and the subsequent layers follow the same kernels as in the augmented problem. Their positive entropies can only decrease and the negative chain entropy is unchanged. A receiver retains the answer when the index agrees and uses a default otherwise. Its original error is at most $e_i+p_i$. Thus the original region contains the point with rate $R$ and budgets $e_i+(R+1)/s$. This implication is affine, so it passes to mixtures and limits before we impose any restriction on $R$.

For $R\le16k$ the added distortion is at most $2^{-16}$. Substituting $D=2^{-12}+2^{-16}$ and $g=1/4$ into the lower bound of~\eqref{eq:13} and subtracting the unchanged code rate at $2^{-12}$ gives a gap per pair, including the contribution for odd receiver counts, of at least
\[
 1/4-2^{-10}-96(2^{-12}+2^{-16})-(4\cdot511+2)2^{-32}>1/5.
\]
Rates above $16k$ already exceed $a(15+2^{-10})+c+a/5$. Hence the lower bound covers the entire region.

For two receivers the construction also admits symmetry under simultaneous relabeling of the receivers, source coordinates and output indices. A fair public permutation, included in the source and side observations, assigns the two roles. Labels and output triples are indexed by physical receiver. Swapping the physical receivers swaps their labels and composes the public assignment with the swap. Since a physical receiver needs the same role at both matched positions, the encoder matches within each permutation class. The class sizes are public, so the two indices can be concatenated and padded to their largest total length. For fixed $m$ the overhead is $O(\log b)$ and the sum of the expected error counts is $O(\sqrt b)$ by~\eqref{eq:7}.

For the converse we remove the labels as above, leaving the permutation public. After the pair reduction in Theorem~\ref{thm:ds}, the arithmetic mean bounds the common maximum from below. Conditional on either permutation, this mean and the sum of the private terms are invariant under exchanging the roles. Since both observations contain the permutation, we can apply the proof of~\eqref{eq:9} in each class and average. The preceding numerical bound still holds, and the operational rate is at most 15 even at vanishing distortion. This symmetry need not imply exchangeability conditional on a fixed source letter.

\section{Equality cases, small alphabets and the uncorrected formula}\label{sec:9}

\subsection{Single receiver}
We first recall the individual converse that underlies several equality cases. Let $W_i(D_i)$ be the minimum of $I(X;U|Y_i)$ subject to $U-X-Y_i$ and the required reconstruction. The map reduction in Section~\ref{sec:3} makes the optimization compact. One private layer achieves this Wyner--Ziv rate~\cite{WZ}. For the converse a message $M$ induces the auxiliary $U_t=(M,Y_i^{-t})$, where $Y_i^{-t}$ omits coordinate $t$. Memorylessness gives $U_t-X_t-Y_{i,t}$ and
\[
 \sum_t I(X_t;U_t\mid Y_{i,t})
 =bH(X\mid Y_i)-\sum_t H(X_t\mid M,Y_i^b)
 \le I(X^b;M\mid Y_i^b)\le H(M).
\]
Including an independent uniform time index in the auxiliary and passing to the closure gives the individual converses used above.

\subsection{Acyclic deterministic observations}
When the observations are deterministic, the incidence graph gives a simple sufficient condition for equality. Its two vertex classes are the supported source letters $x$ and the tagged side values $(i,y)$, with an undirected edge from $x$ to $(i,Y_i(x))$ for each $i$. If the graph is a forest, then for arbitrary losses
\[
 R_*=L=C=\max_i W_i(D_i).
\]
To see this, let $P_{v,x}$ be the optimal local reproduction distribution conditional on $x$ at an adjacent vertex $v=(i,y)$. Since the encoder knows the deterministic side observation, the reproduction itself can serve as the local auxiliary by data processing. We construct a common random vector with one entry per side vertex $v$ and independent entries conditional on $x$. If $v$ lies in the component of $x$, its entry has law $P_{v,x'}$, where $x'$ is the first source vertex on the unique path from $v$ to $x$. Otherwise its law is fixed. For every side vertex $w$ and every $v\ne w$, this law is constant over the neighbors $x$ of $w$. Indeed, the first edge from $v$ toward $w$ is the same for all these destinations, including a destination on that path. Thus conditional on side value $w$, the other entries provide no further information about the source even given the $w$ entry. The common description alone therefore realizes each local reproduction law at its individual information cost.

\subsection{Stochastically degraded observations}
Under stochastic degradation~\cite{HB,TCG} we can number the receivers from weakest to strongest and couple their observations as $X-Y_k-\cdots-Y_1$. This coupling preserves all individual channels and hence all costs and errors. Then $L$ equals the operational rate, given by the closed nested-layer boundary with cost and reconstructions
\[
 \sum_{i=1}^k I(X;U_i|U_{<i},Y_i),\qquad
 \hat X_i=f_i(U_{\le i},Y_i).
\]
In~\eqref{eq:1}, successive layers addressed to $\{i,\ldots,k\}$ achieve this cost because the weakest target maximizes the conditional entropy. For the converse, let $Y_{k+1}=X$. For each $i$, replacing coordinates from left to right gives a telescoping expansion of $I(M;Y_{i+1}^b)-I(M;Y_i^b)$. Independence across time expresses it as a sum of differences of the form
\[
 I(M,Y_{i+1}^{<t},Y_i^{>t};Y_{i+1,t})
 - I(M,Y_{i+1}^{<t},Y_i^{>t};Y_{i,t}).
\]
The common first argument $V$ of the two mutual informations satisfies $V-X_t-Y_{i+1,t}-Y_{i,t}$. Hence the difference equals $I(V;Y_{i+1,t}\mid Y_{i,t})$. Passing the past through the degradation channel symbol by symbol gives $Y_i^{<t}$. This stochastic map on $V$ cannot increase the difference. All weaker side blocks with coordinate $t$ omitted can then be generated from $Y_i^{-t}$ without further change in the difference. The resulting auxiliary is $T_i=(M,Y_1^{-t},\ldots,Y_i^{-t})$.

Let $T_0$ be constant. The Markov condition $T_i-X_t-Y_{i,t}$ and the prefix property give
\[
 \begin{aligned}
 &\sum_{i=1}^k\big[I(T_i;Y_{i+1,t})-I(T_i;Y_{i,t})\big]\\
 &\qquad=\sum_{i=1}^k\big[I(X_t;T_i\mid Y_{i,t})
                          -I(X_t;T_{i-1}\mid Y_{i,t})\big]\\
 &\qquad=\sum_{i=1}^k I(X_t;T_i\mid T_{i-1},Y_{i,t}).
 \end{aligned}
\]
The first equality uses $Y_{k+1,t}=X_t$ and reindexes the positive terms. The original block sum is $I(M;X^b|Y_1^b)\le H(M)$. Including a uniform time index in the first layer gives the required losses and rate bound.

This argument covers arbitrary binary symmetric channel (BSC) observations of a single binary source. After output relabeling makes all crossover probabilities at most $1/2$, the channels can be realized by cascading independent BSCs in increasing order of crossover probability. For $k=2$ the result extends to $C$ by~\eqref{eq:11}. For $k>2$ layers addressed to intermediate subsets can be essential.

Together, the forest and degradation criteria imply that a two-receiver deterministic counterexample requires at least two symbols in each side alphabet and at least four supported source symbols. Comparable partitions give degraded observations. On at most three source letters, the only incomparable case consists of two distinct singleton-versus-pair partitions on three letters, whose incidence graph is a forest. Even for noisy observations, a constant side at one of two receivers forces degradation.

\subsection{Conditional less-noisy case}
For two receivers, a lossless function demand allows a weaker channel comparison~\cite{TOW}. Suppose receiver one must reproduce $A=A(X)$ at vanishing Hamming loss, $H(A|Y_1)\ge H(A|Y_2)$, and for every $U-X-(Y_1,Y_2)$ at the specified law,
$I(U;Y_2|A)\ge I(U;Y_1|A)$. Then $R_*=L=C$ at $(0,D_2)$ and the rate is
\[
 H(A|Y_1)+W_{(A,Y_2)}(D_2),
\]
where the second term is the single-receiver rate with side information $(A,Y_2)$. A common description of $A$ followed by a private layer for the second receiver achieves this rate. For the converse we split $I(X^b;M|Y_1^b)$ into the demand term, at least $bH(A|Y_1)-o(b)$ by the error inequality, and $I(X^b;M|A^b,Y_1^b)$. To bound the latter, we expand $I(M;Y_2^b\mid A^b)-I(M;Y_1^b\mid A^b)$ by the same telescoping argument. With $U_t=(M,A^{-t},Y_2^{<t},Y_1^{>t})$, the $t$th difference is
\[
 I(U_t;Y_{2,t}\mid A_t)-I(U_t;Y_{1,t}\mid A_t)\ge0.
\]
Indeed the context without $M$ is independent of the current sample, and $U_t-X_t-(Y_{1,t},Y_{2,t})$. Since $M-X^b-(A^b,Y_i^b)$, subtracting $I(M;Y_i^b\mid A^b)$ from $I(X^b;M\mid A^b)$ for each $i$ gives
$I(X^b;M|A^b,Y_1^b)\ge I(X^b;M|A^b,Y_2^b)$. The single-receiver bound with the function available as side information now gives the second term in the rate formula.

If every receiver wants the same function at zero loss, common transmission and the individual bound give $\max_i H(A|Y_i)$ for arbitrary channels. For $A=X$ this is Sgarro's formula~\cite{Sgarro}.

\subsection{Uncorrected subset formula}
The preceding equality results concern achievable descriptions. The uncorrected expression behaves quite differently. For $k\ge3$, the example in~\cite[Example~3]{TCG} extends to every source by two-out-of-$k$ secret sharing~\cite{Shamir}. For a prime $p>\max(k,|X|)$, we embed $X$ in the residue field and introduce a uniform independent $J$. The only nonconstant layers are $U_{[k]\setminus\{i\}}=J+iX$ for $i=1,\ldots,k$. Each share is independent of $(X,Y)$ and has only constant strict supersets. Every receiver sees at least two shares and can recover $X$ by subtraction and division. Yet every term of~\eqref{eq:2} is zero. Thus on the feasible domain $H_0=0$ and
\begin{equation}\label{eq:14}
 H_0=R_* \quad\Longleftrightarrow\quad
 D_i\ge \mathbb E\min_a \mathbb E[d_i(X,a)|Y_i]\quad\text{for every }i.
\end{equation}
The right side gives a zero-message code. Conversely, if a single-receiver rate is zero, compactness gives a zero-information auxiliary. Since this auxiliary is conditionally independent of $X$ given the side information, it cannot improve on the best decision based on that observation alone. For a fair bit with constant side information and lossless demands, $R_*=1$ and $H_0=0$. The sizes $|X|=2$, $|Y_i|=1$ are minimal for strict failure, since a singleton source requires no communication. A uniform source $X$ of size $2^k$ with the same side information and demands gives $R_*-H_0=k$. Nonnegativity rules out a gap of the other sign for $H_0$ when $k\ge3$.

\subsection{A binary separation for common and private descriptions}
Restricting the encoder to common and private descriptions can increase the rate even when the ordered-subset rate is exact. A fair source bit suffices for an example with $k\ge3$. Two active receivers observe it through BSCs of crossover probability $1/4$ and require vanishing Hamming error. The remaining receivers have constant side information and vacuous loss. A layer for the active pair alone and the individual converse give $R_*=L=h_2(1/4)$, where $h_2$ denotes binary entropy. In the formula for $C$, let $u=I(X;W)$. A blind receiver forces the common cost to be at least $u$. Each active observation is an equal mixture of revealing the bit and replacing it by an independent fair bit. Revealing the mixture flag can only decrease conditional entropy, so $H(X|W,Y_i)\ge (1-u)/2$. The private costs therefore sum to at least $1-u-K(e_1+e_2)-2c_K(2)$ by the entropy penalty in Section~\ref{sec:4}. After adding the common cost and taking closure at zero loss, we may let $K$ tend to infinity. Uncoded transmission gives the matching upper bound $C=1$. The sizes $|X|=2$, $\max_i|Y_i|=2$ are minimal for this failure. With constant side information at every receiver, \eqref{eq:15} below forces equality. The gap is $1-h_2(1/4)=\frac34\log 3-1>1/8$ by $3^2>2^3$.

The multiplicative loss of $C$ can be at least $k-1$. Suppose $k-1$ active receivers observe a fair bit through identical erasure channels with erasure probability $1/(k-1)$. The remaining receiver is blind and has vacuous loss. The active receivers require vanishing error. The individual rate of $1/(k-1)$ is attainable by one description for the active subset. In the preceding argument the active private costs now total at least $(k-1)(1-u)/(k-1)=1-u$, so $C=1$. A lower bound on $C$ alone can therefore overstate the penalty for ordered subsets.

These examples distinguish the two product constructions in~\eqref{eq:11} and~\eqref{eq:3}. For independent groups of one or two receivers, $L=R_*$ precisely when every group attains its operational rate with local common and private descriptions. The example with a blind receiver shows that the global rate $C$ need not have this property. Repetition with the same receivers, on the other hand, permits the gain from matching across positions in Section~\ref{sec:4}. In both settings the correlation among the side observations conditional on $X$ is immaterial.

\section{Sharp distortion range over instances and side alphabet bounds}\label{sec:10}

We now prove Theorem~\ref{thm:growth}. The side information bounds the gain from block coding for arbitrary losses. For function Hamming losses, the number of budgets below one determines whether this gain can grow without bound as the instance varies.

\subsection{Side information ceiling}
The key observation is that the entire tuple of reconstructions can serve as a common description. We show that at feasible budgets, for any coupling of the given side channels,
\begin{equation}\label{eq:15}
 0\le L-R_*\le C-R_*
 \le\min\left\{H(X),\ I(X;Y_1,\ldots,Y_k)\right\}
 \le\sum_i\log|Y_i|.
\end{equation}
Indeed, for a code of block length $b$ with message $M$ and reconstruction tuple sequence $\hat Z^b$, memorylessness and data processing give
\[
 \sum_t I(X_t;\hat Z_t)\le I(X^b;\hat Z^b)
 \le I(X^b;M,Y^b)\le H(M)+b I(X;Y).
\]
The joint law of a uniformly selected source coordinate and its reconstruction tuple defines an \emph{encoder kernel} given that coordinate of $X$. The encoder draws a new tuple from this kernel independently of the actual side observations conditional on $X$. Each receiver simply reads its component of the common tuple, so the average losses are unchanged. The common cost is at most the mutual information between the tuple and $X$. Including the independent time index bounds this information by the average of the coordinate mutual informations. Closure and the option of sending $X$ give~\eqref{eq:15}. We may minimize the bound over couplings. In particular, fixed individual side sizes imply an $O(k)$ upper bound regardless of the source alphabet, and Theorem~\ref{thm:finite} attains this order.

\subsection{How many budgets are active?}
For function Hamming loss, a budget of one or more places no restriction on the receiver. If all budgets are at least one, constant answers suffice. If just one is below one, a private layer for that receiver attains its single-receiver lower bound. In either case $L=C=R_*$.

With two active receivers the situation changes. After relabeling, suppose $D_1,D_2<1$ and write $u_i=1-D_i$ for $i=1,2$. The family from Section~\ref{sec:7} has parameters
\[
 N=64t\,16^t,\qquad p=4^{-t},\qquad m=pN^4,\qquad \rho<2Np.
\]
For the pair alone, the answers carry no tag, so $d=N$. At positive distortion a fixed price would allow the entropy penalty $c_K(N)$ to grow with the alphabet. The choice $K=\log N$ keeps $c_K(N)=\log(2-1/N)<1$, while each required correct answer contributes on the scale of $\log N$. The first inequality of~\eqref{eq:9} and Theorem~\ref{thm:ds} give
\[
 \begin{aligned}
 L=C &\ge \log m-\log N-\log\rho-(D_1+D_2)\log N-2c_K(N)\\
     &>(u_1+u_2)\log N-3,
 \end{aligned}
\]
since $\log m-\log N-\log(2Np)=2\log N-1$. Thus the relation used at zero distortion also yields a lower bound at the prescribed positive distortions.

The encoder serves both receivers with the pair code at vanishing loss on a fraction $\min(u_1,u_2)$ of the samples. On a fraction $|u_1-u_2|$ it sends only the answer for the receiver with larger $u_i$. The rest receive default answers. Each receiver is thus served on a fraction $u_i$ of the samples. A word of $n$ answers costs at most $\lceil n\log N\rceil$ bits, so rational approximation and closure give
\[
 R_*\le (u_1+u_2)\log N-t\min(u_1,u_2).
\]
The saving of $t$ bits on each jointly served sample follows from $\tfrac12\log m=2\log N-t$. The pair gap therefore exceeds $t\min(u_1,u_2)-3$, which grows without bound as $t$ increases with both budgets fixed. The remaining receivers may have constant demands and constant side information at any prescribed nonnegative budgets. The projection argument of Section~\ref{sec:7} preserves the lower bound.

\subsection{Choosing the alphabets}
At a fixed common distortion $0\le D<1$, let $\delta=1-D$. For $a=\lfloor k/2\rfloor$ independent pairs and a possible singleton with constant demand, \eqref{eq:11} gives a gap exceeding $a(t\delta-3)$ with source size $(2m)^a$. A fixed integer $t>4/\delta$ gives a linear gap with a side alphabet bound depending only on $D$. To obtain the larger gap, we let
\[
 t=\left\lceil\frac{\log k+10}{\delta}\right\rceil .
\]
Then $t\delta-3\ge\log k+7$, which implies the claimed lower bound. Each receiver's side alphabet has size at most
\[
 \max_i|Y_i|=2N=128t\,16^t
 =O_D\big((1+\log k) k^{4/(1-D)}\big).
\]
This estimate includes the logarithmic factor. Since $k\ge2$, a fixed integer exponent depending on $D$ absorbs both that factor and the implicit constant. The source size satisfies $\log|X|=a(1+14t+4\log(64t))$. By~\eqref{eq:15}, a gap of order $k\log k$ requires both $\log|X|$ and $\sum_i\log|Y_i|$ to be at least of that order. Thus a uniform constant bound on individual side sizes is insufficient, although some receivers may have constant observations.

\paragraph{Comparison with the formal construction.}
Theorem~\ref{thm:growth} requires only the existence of a polynomial bound. The Lean proof uses a different family, with $N=2^{16t}$, $m=2^{62t}$ and a pair gap of at least $t\delta-7$. We denote its fixed integer by $q$, where $q\delta>9$, to distinguish it from the number $a$ of pairs. With $t=q\lceil\log k\rceil$ and $k\ge2$,
\[
 t\delta-7>\log k+1,\qquad
 2^{16t+1}\le k^{32q+1},
\]
because $1\le\log k\le\lceil\log k\rceil\le2\log k$. Both constructions give the gap in the theorem. The analytic construction above gives the sharper side estimate with exponent $4/(1-D)$ and a logarithmic factor. The formal proof supplies the exponent $32q+1$.

\paragraph{Contrast with the uncorrected expression.}
For~\eqref{eq:2} with $k\ge3$, a single budget below one suffices for a gap in the opposite direction. With constant side observations, a receiver that demands a uniform source symbol has minimum error $1-1/|X|$ in the absence of communication. A sufficiently large alphabet makes this error exceed the budget, so~\eqref{eq:14} gives strict inequality.

\section{Binary sides and binary answers}\label{sec:11}

To obtain the linear gap in Theorem~\ref{thm:binary} with binary observations, we exploit a feature of the matching code. A receiver with just one bit of a question can copy the corresponding answer bit from a matched position. In Section~\ref{sec:4}, however, finding that position also requires the entire tag sequence. Reversal symmetry lets the two halves of the block play the role of the tags.

\subsection{Removing the tag}
For $N=256$, $m=2^{30}$ and $p=1/4$, we construct a relation invariant under the involution $\tau(u,v,a,b')=(a,b',u,v)$ on $[N]^4$. Its size-two orbits already form pairs, and we pair its $N^2$ fixed points arbitrarily. Each pair is included with probability $p$, independently of the other pairs. The $N^4/2$ trials yield a mean of $m/2$ selected pairs. By the binomial argument of Section~\ref{sec:5}, the probability of obtaining at least this many pairs is at least one half.

For a fixed table and unit vectors, the coefficients $x_u y_v$ of tested cells belonging to the same pair now multiply the same random variable. The sum of squares of the grouped coefficients is at most two by $(a+b)^2\le 2(a^2+b^2)$, since the tested cells are distinct. The concentration argument therefore applies with $C_p/2$. At $r=1/40$ and $\ell=3800$, condition~\eqref{eq:10} still holds with its exponent \emph{halved}, even with the factor for two orientations. Deleting whole pairs gives a $\tau$-invariant relation of size $m$ satisfying~\eqref{eq:6}. As before, a fixed lexicographic order specifies the first such relation.

The source $X=Z$ is uniform on $E$, with questions $(u,v)$ and demands $(a,b')$. The posterior argument now needs only one orientation and gives~\eqref{eq:9} with $d=N$. In a block of even length the encoder matches the first half of the records to the \emph{reversals} of the second half. Invariance makes these two words independent and uniform. An exact match gives both answers in both directions. The same permutation list suffices, and there is no tag imbalance. At $b=2^{64}$ the rate is below $15+2^{-10}$ and each receiver's error is at most $\sqrt{(m-1)/b}<2^{-16}$.

\subsection{Splitting and merging}
We replace each of the two receivers by eight receivers, one per bit position. Each observes a single question bit and demands the corresponding answer bit. Since the two halves and the permutation are known, the same message serves all sixteen receivers. For the converse we merge each group of eight into a single receiver with all eight side bits. Each target set maps to its image under this merger. A merged receiver knows every earlier layer available to any constituent receiver and observes the full side vector. Thus no positive maximum in~\eqref{eq:1} increases, and the negative entropy is unchanged. Running all constituent decoding rules gives whole-symbol error at most the sum of their errors. The argument passes to the closure and applies to arbitrary groupings.

For $n=\lfloor k/16\rfloor$ independent copies, any remaining receivers duplicate the first bit receiver. We merge these duplicates into its group and ignore their extra outputs. By the union bound, each of the two merged receivers per copy has budget $8\cdot2^{-16}$. At these budgets the merged list rate is at most the original list rate. Applying~\eqref{eq:11} to the $n$ merged pairs and subtracting the rate of the bit-copying codes gives a lower bound on the original gap. By~\eqref{eq:9} with $K=32$ and answer alphabet size 256, the gap divided by $n$ is greater than
\[
 1/40-2^{-10}-16\cdot32\cdot2^{-16}-4(256-1)2^{-32}>1/100.
\]
Here we used $-\log(1-r)>r$. The source size is $2^{30n}$. Each observation and demand has a two-letter alphabet, and we can arrange for both symbols to occur at every bit position. For each receiver in the original pair, the support of its question has size at least $m/N^3=64$. A common permutation of the $N$ symbols of the question and its corresponding answer sends two supported symbols to the all-zero and all-one words. Reversal invariance gives the same support for the corresponding answer. If all side observations are constant, \eqref{eq:15} forces equality. This proves the minimum in Theorem~\ref{thm:binary}.

\paragraph{Fewer receivers.} For $2\le k<16$, let $h=\lfloor k/2\rfloor$. Each question and answer can be represented by $h$ digits in base $\lceil256^{1/h}\rceil$. Mapping invalid output tuples to a fixed symbol gives whole-symbol error at most $h\,2^{-16}$, so the same comparison applies. Unused receivers can be duplicates. Combining this construction with the side budget of 190 from Section~\ref{sec:6} gives the following upper bounds on the minimum required side alphabet size.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Receivers & 2--3 & 4--5 & 6--7 & 8--11 & 12--15\\
\midrule
Maximum side size & 190 & 16 & 7 & 4 & 3\\
\bottomrule
\end{tabular}
\end{center}

\section{Scope of the conclusions}
The constructions give different bounds on the alphabet sizes needed for a gap. For two receivers with arbitrary side channels, the minimum source size for a strict $L$ gap lies between $2$ and $24\,646\,260$, and the smallest possible maximum side alphabet size lies between $2$ and $190$. The two upper bounds come from different instances. For deterministic observations, Section~\ref{sec:9} raises the source lower bound to four. Theorem~\ref{thm:binary} settles the side alphabet minimum for $k\ge16$. Our results leave open whether binary observations suffice for fewer than 16 receivers.

The distortion classification of Theorem~\ref{thm:growth} allows the instance to vary with the budgets. For a fixed instance the regularization in Section~\ref{sec:3} gives no finite cutoff on the block length needed to witness a gap. The degraded and conditional less-noisy cases leave the general classification of lossy pairs open. A further question is whether a gap persists when all receivers measure Hamming loss on the entire source at positive distortions. The common loss of Section~\ref{sec:8} permits several correct outputs for each source letter.

\paragraph{Extent of verification.}
The accompanying program \texttt{verify.py} uses integer and rational arithmetic for the four parameter choices in Section~\ref{sec:6}, the finite comparisons in the moment optimization, and the halved exponent and bit-error bound in Section~\ref{sec:11}. It checks the projection inequality on 224 binary linear examples by computing ranks. It exhausts 4,096 length-four blocks for a small tagged relation and 256 for a small reversal-invariant relation. Additional checks sample the scaling inequalities and the elementary examples of Section~\ref{sec:9}. The general entropy inequalities, the uniform growth bounds and the existence of the large relations and permutation lists follow from the proofs. The program does not construct those large objects.

\paragraph{Formalization.}
A companion Lean~4 archive (\texttt{heegard-berger-all-k-lean4-v102.tar.gz}) formalizes Theorems~1--3, Proposition~4, and Theorem~5 in the finite-alphabet model of Sections~1 and~2, with \texttt{SCOPE.md} mapping each numbered result to its Lean declarations. The formal proofs use alternative finite relation and padding constructions and establish the polynomial growth bound of Theorem~3 for $k\ge 2$ with a different exponent from the explicit estimate in Section~10. Unnumbered examples, optimization of the sufficient moment test, and the standalone numerical checks in \texttt{verify.py} are outside its scope.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean~4 formalization, verification scripting, and manuscript drafting.

\end{document}